\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\adj}{\operatorname{adj}}
\title{Null tests, conditional fibres, and random measurement resources in physical inverse problems}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{29 December 2026 (Revision 4; citation refresh)}
\begin{document}
\maketitle
\begin{abstract}
A physical test of a null hypothesis may use fewer settings than the reconstruction of the corresponding observable or object, even allowing arbitrary randomized feedback. We establish this distinction quantitatively in same-energy scattering and coherent multiport readout, and relate it to finite-time thermal certification. For a weak two-channel local potential in a twisted cube, one randomized crossing cannot detect sufficiently small fixed conversion at prescribed confidence, two crossings detect at the precision floor, yet any two adaptive randomized exact crossings have worst expected conversion-probability error bounded below by a positive constant times the squared interaction strength. Three suffice for stable estimation. For a lossless device with two illuminated inputs and at least three outputs, the accessible object is the tuple of rank-at-most-one row effects summing to identity. We prove that three randomly chosen pure input commands recover each fixed tuple with arbitrarily prescribed high confidence and a uniform linear bounded-error guarantee, whereas every prescribed menu of three or fewer has a physical alias. Three deterministic commands with feedback now recover every tuple exactly, including dark rows; for adversarial bounded probability errors $\rho$ they give uniform error $O_n(\rho^{1/(2n-3)})$. We prove that every deterministic three-command policy, even with full feedback, has worst-case error $\Omega(\rho^{1/3})$, so the cube-root rate is sharp for three outputs and deterministic linear stability is impossible even with more outputs. Two adaptive commands have zero exact recovery probability under a smooth prior, although for three outputs two basis commands suffice for exact reciprocity certification. The results distinguish nuisance elimination, conditional information loss, and random-design confidence from simultaneous uniform identifiability. A fourth model, an anisotropic unital quantum-memory collision process, has one binary exact Bell test but needs six binary settings for model-family recovery, with a quantitative adaptive fibre lower bound. Even all-copy untagged data identify the family parameter but admit a common physical classical-memory simulator. These results do not identify a general quantum theory or conflate exact readout settings with statistical shots.
\end{abstract}

\section{Scope and the operational distinction}

An observable question often does not require full tomography: physical records can be rich enough to test a specific null and still too poor to estimate a quantitative response. Moreover, a random design can distinguish every \emph{fixed} specimen with high probability without there being one deterministic menu that works for all specimens. These are different orders of quantifiers. We use four models of finite measurement information, with no identification of a setting across different physical instruments.

A policy has a hard budget of settings, may choose subsequent commands measurably as a function of earlier replies, and may use a random seed independent of the unknown. Errors are bounded in the specified reported coordinates; they may depend on the realized seed and history. In the noiseless model the error is set to zero. Exact identification refers to the full object up to equality of all permitted records, not an unobservable representation. Testing is at fixed worst-case confidence unless explicitly exact. Within each model the physical setting and reply contracts are identical for testing and recovery. A scalar crossing and a complete categorical probability vector are different records, neither identified with one shot.

Our new results extend the fixed-setting detection/quantification separation in two-channel scattering \cite{scattering} to arbitrary adaptive randomized scalar queries. We also sharpen the fixed omitted-input reciprocity model \cite{reciprocity} by determining the deterministic adaptive exact count and the randomized and fixed-nonadaptive counts for stable reconstruction of its accessible effects. The third, thermal model \cite{thermal} has an existing quantitative separation whose mechanism is reviewed in Section 5. Literature on coupled-channel finite-volume spectra \cite{doring,doring2} and phase retrieval \cite{conca,kiraly} establishes important nearby baselines. In particular the collective positivity and unit-sum constraints of a positive operator-valued measure (POVM) can improve detector tomography \cite{gianani}. That work provides rank-independent convex certificates and numerical evidence of compressiveness. Our rank-at-most-one prior follows from the stated lossless scattering model, and we prove precise small-dimensional randomized stability and alias results, not a general rank-independent certificate or a new principle of compressive tomography.

\section{A nuisance-prior lower bound}

\begin{lemma}[Uniformly smoothed scalar nuisance]\label{lem:tv}
Let $b$ be uniform on a fixed finite interval $I$ of positive length. Let $h_j(b)$, $j=0,1$, depend on an arbitrary command $u$, with uniformly positive and bounded derivatives in $b$, $h_0'$ uniformly Lipschitz, and $\norm{h_1-h_0}_{C^1(I)}\le\epsilon$. The one-command laws of $h_0(b)$ and $h_1(b)$ then have total variation at most $C\epsilon$, uniformly in $u$. With an arbitrary private randomized command independent of $b$, the same bound holds for the joint law including the seed.
\end{lemma}

\begin{proof}
The densities of the two scalar laws are $|I|^{-1}/h_j'(h_j^{-1}(y))$ on their image intervals. Endpoints differ by at most $\epsilon$. On the overlap, the inverse arguments differ by $O(\epsilon)$ by the derivative lower bound. The two inverse Jacobians therefore differ by $O(\epsilon)$ using the $C^1$ comparison and the Lipschitz bound on $h_0'$. Integration proves the claim. The joint law with a seed disintegrates over its identical marginal, so averaging the conditional bounds proves the randomized statement.
\end{proof}

For composite hypotheses, a test with worst false-positive and false-negative probabilities both at most $\alpha$ requires $\TV\ge1-2\alpha$ for every pair of priors supported on the respective hypotheses. This follows by subtracting their mean rejection probabilities. Lemma \ref{lem:tv} is useful because the two priors are chosen \emph{before} the randomized command, unlike separate aliases chosen after seeing a menu. For an unrestricted common additive nuisance the same argument is especially simple: a broad uniform prior of width $2B$ gives $\TV\le C/B$ for shifts bounded by $C$.

\section{Same-energy detection versus quantitative conversion recovery}

\subsection{Physical model and controlled local coordinates}
Fix a centered cubic box with equal masses and thresholds and free Hamiltonian $-\Delta$, a fixed known smooth nonnegative radial profile $W$ of cube average one supported in the interior, and a weak real symmetric two-channel interaction
\[
 H_{\theta}=\operatorname{diag}(-\Delta_{\theta_1},-\Delta_{\theta_2})+
 \lambda W({\bf x})\begin{pmatrix}a&c\\c&b\end{pmatrix}.
\]
The boundary phases are independent in the longitudinal direction and periodic transversely. Take $d=c^2$ (the sign of a single off-diagonal entry is an unobservable channel rephasing), compact rectangular priors with nonempty interiors in $a,b$ and $d\in[0,D]$, and a target $E_*=k^2$ with $0<kL<\pi$. In the convention of \cite{scattering}, $\theta_i=L\sqrt{k^2-\lambda y_i}$. Set $y_1=u$ in a fixed compact interval $\mathcal U$ with positive length strictly above the $a$ prior, and tune $y_2$ to the prescribed physical simple crossing $r_u(a,b,d;\lambda)$ at the target energy. The scalar reply is this intercept (not a full energy spectrum). All expansions below are uniform on a slightly extended compact prior and on $\mathcal U$, for sufficiently small positive $\lambda$.

For clarity, the controlled local coordinates used in \cite{scattering} follow from projecting the periodic-gauge Hamiltonian onto the two constant spatial modes. The remaining free modes have a strictly positive gap from $E_*$ uniformly on bounded detunings; the bounded multiplication perturbation preserves invertibility of the complementary resolvent for small $\lambda$. The scaled Schur matrix is
\[
 G=\begin{pmatrix}a-u&c\\c&b-y_2\end{pmatrix}+O(\lambda).
\]
Norm-convergent resolvent expansion on the gapped complement also gives uniform derivatives of any fixed order in the detunings and matrix parameters on compact subdomains. The true determinant and its simple continued root are even analytic in $c$ by channel rephasing, hence have the requisite $d$ derivatives at zero by the even series. The nominal determinant has simple $y_2$ derivative $u-a$ at its upper low-mode root; its other eigenvalue there is $-(u-a)-d/(u-a)<0$. The uniform implicit-function theorem gives the actual branch
\begin{equation}
 r_u=b+\frac{d}{u-a}+e_u,\qquad
 \norm{e}_{C^3}\le C\lambda .                           \label{eq:root}
\end{equation}
The derivative bounds include $u$. This is also valid for arbitrarily close choices of $u$. When $d=0$, exact decoupling gives $r_u=r_0(b)$ independent of $a,u$; this is a physical identity stronger than a perturbative estimate. In particular $\partial_b r_u=1+O(\lambda)$ and $\partial_a e_u=O(\lambda d)$.

The infinite-volume $s$-wave conversion probability $P$ is from the same $W$ and interaction on $\mathbb R^3$. The regular radial matrix solution satisfies
\[
 Y(r)=\frac{\sin kr}{k}I+
 \lambda\int_0^r\frac{\sin(k(r-s))}{k}W(s)
 \begin{pmatrix}a&c\\c&b\end{pmatrix}Y(s)\,ds.
\]
Outside the support, the incoming and outgoing coefficient matrices from the Volterra equation give $S_0=I-i\lambda B A+O(\lambda^2)$, with $A$ the real symmetric two-channel matrix and $B=2k^{-1}\int W(s)\sin^2(ks)\,ds>0$ in this normalization. The off-diagonal is odd analytic in $c$. Consequently
\begin{equation}
 p:=P/\lambda^2=d\bigl(B^2+O(\lambda)\bigr),              \label{eq:P}
\end{equation}
with uniform first derivatives as well. This controlled relation to the actual scattering probability, rather than estimating just a surrogate coupling, will be essential.

\subsection{Sharp decision and recovery counts under random feedback}
\begin{theorem}\label{thm:scatter}
Fix the physical prior, detuning interval and bounded intercept error $\rho$ described above.
\begin{enumerate}
\item For any fixed desired worst error $\alpha<1/2$, one randomized scalar crossing cannot distinguish the null from all alternatives at sufficiently small fixed positive $P/\lambda^2$, even with exact data. Two prescribed distinct crossings test nonzero conversion down to the scale $\lambda^2\rho$ with worst-case bounded errors.
\item For sufficiently small positive $\lambda$, every policy of at most two adaptive randomized crossings in $\mathcal U$ satisfies
\[
 \sup_{a,b,d}\mathbb E|\widehat P-P|\ \ge c\lambda^2
\]
even at exact precision. Here $c>0$ depends only on the fixed model. Three prescribed distinct crossings estimate $P$ with error $O(\lambda^2\rho)$. In particular two exact crossings cannot recover the quantitative target even with arbitrary measurable feedback.
\end{enumerate}
\end{theorem}

\begin{proof}[Part 1]
Fix an interior $a$ and a small fixed $d_*>0$. On the null use $(a,b,0)$, and on the alternative $(a,b,d_*)$, both with a uniform prior on one common interior interval for $b$. By \eqref{eq:root}, the scalar maps at fixed $u$ differ in $C^1(b)$ by $O(d_*)$, including mixed derivatives, and are increasing with derivatives bounded below. Lemma \ref{lem:tv} bounds $\TV$ of the one-query experiment by $C d_*$ independently of any seed. Choose $d_*$ so that this is below $1-2\alpha$. Equation \eqref{eq:P} supplies the required positive alternative probability scale.

For two fixed distinct choices $u_1,u_2$, the exact difference is
\[
 r_{u_1}-r_{u_2}=d\left[(u_1-a)^{-1}-(u_2-a)^{-1}+O(\lambda)\right].
\]
Here the $O(\lambda d)$ remainder follows from common value at $d=0$ and the $d$ derivative bound. The coefficient is uniformly separated from zero in magnitude. Reject when the absolute noisy difference exceeds $2\rho$; this certifies at $P\ge C\lambda^2\rho$. Conversely fix $a,b$ and use a small $d_*=c_0\rho$ versus $d=0$. By \eqref{eq:root}, all legal replies are within $2\rho$ of their null values if $c_0$ is sufficiently small. At every command their error neighborhoods overlap, giving a common adaptive transcript with the same seed. The alternatives have $P\asymp\lambda^2\rho$. This matching lower uses the same pair at every setting and not a pair chosen after each seed.
\end{proof}

\begin{proof}[Part 2: adaptive quantitative lower bound]
Restrict to a small interior rectangle $\mathcal A_0\times\mathcal B_0\times\mathcal D_0$ with $d\ge d_{\min}>0$, and use the uniform product prior independent of the private seed. Choose the widths in $a,d$ small enough, and $\mathcal B_0$ sufficiently interior to an extended $b$ interval, so for any possible first reply $y$ and fixed $u\in\mathcal U$ the equation $r_u(a,b,d)=y$ solves for $b=\beta(u;y,a,d)$ throughout $\mathcal A_0\times\mathcal D_0$. This is achieved uniformly by $\partial_b r_u$ bounded away from zero and the positive margin in $b$. This extension is only an analysis domain; the true prior remains the smaller physical box.

Freeze the seed. The first command $u$ is fixed. Change coordinates $(a,b,d)\mapsto(y,a,d)$: the prior has uniformly bounded density on its image, and the $y$ range has uniformly bounded length. At fixed $y$ the second command $v=v(y)$ is fixed by the policy, whether or not the map $v(\cdot)$ is continuous. If $v\ne u$, the exact second observation can be re-expressed as
\[
 z=\frac{r_v(a,\beta,d)-y}{v-u}
   =-\frac{d}{(u-a)(v-a)}+O(\lambda).
\]
The $O(\lambda)$ error is uniform in $C^1(a,d)$ even when $v-u$ becomes arbitrarily small, by the $u$ derivative in \eqref{eq:root} and integral divided differences; the derivatives of $\beta$ are uniformly bounded. Likewise $p(a,\beta,d)=d B^2+O(\lambda)$ in $C^1$. Hence
\[
 |\partial_a z|\ge c_0>0,\quad |\partial_d z|\le C,\qquad
 \partial_d p\ge c_1>0,\quad |\partial_a p|\le C\lambda .
\]
The $a$ derivative of $z$ has a fixed sign on the rectangle. To see uniform global injectivity, compare two points by coordinate paths within it:
\[
 \begin{split}
 |a-a'|&\le C(|z-z'|+|d-d'|),\\
 |d-d'|&\le C(|p-p'|+\lambda|a-a'|).
 \end{split}
\]
Absorb the small last term. Thus $(a,d)\mapsto(z,p)$ is bi-Lipschitz with uniform constants; the determinant of its derivative is bounded away from zero by the displayed derivative bounds. All $z$ ranges are bounded independently of how close $u,v$ are.

At a fixed first reply $y$, change variables to $(z,p)$ in the integral of the original prior. The resulting density is bounded uniformly by a constant, also when restricted to the subset of feasible original $b$ values. There is no derivative of the adaptive rule: we make the change of variables separately at each $y$. For any estimate $\widehat p(y,z)$, the event $|\widehat p-p|\le\eta$ restricts $p$ to a slice of length $2\eta$. Fubini over the bounded $z,y$ ranges bounds its prior probability by $C\eta$. For a repeated command $v=u$, or a policy stopping early, use $\partial_d p\ge c_1$ at fixed $y,a$ and integrate the same slice bound in $a,y$ instead. A zero-command policy is no stronger than an ignored first command.

Both the prior and the constants are common to every seed. Averaging therefore gives probability of error larger than $\eta$ at least $1-C\eta$ for \emph{every} adaptive randomized policy. Choose a fixed small $\eta$ so the bound is positive. Its worst expected $p$ error is at least its prior-average error, which is at least $\eta(1-C\eta)$. Returning to $P=\lambda^2p$ proves the bound. The argument uses exact replies, permissible even in the bounded-error contract, and never proposes using a noisy divided difference as an estimator.
\end{proof}

\paragraph{Stable three-query upper bound.}
For three prescribed distinct choices, the source result \cite{scattering} may be checked by two differences at $\lambda=0$: they equal $d g_i(a)$, where the two positive rational factors have a ratio with derivative bounded away from zero on the fixed prior. Their differences control $|d-d'|+\min(d,d')|a-a'|$ uniformly through $d=0$; one intercept then controls $|b-b'|$. The true $O(\lambda)$ correction obeys the same weighted secant estimate times $C\lambda$ because $\partial_a e=O(\lambda d)$ and $\partial_b e,\partial_d e=O(\lambda)$. Absorbing it yields, for any two feasible parameters,
\[
 \norm{r-r'}_\infty\asymp |b-b'|+|d-d'|+\min(d,d')|a-a'|.
\]
Equation \eqref{eq:P} gives a corresponding Lipschitz bound for $P$ with factor $C\lambda^2$. Any model fitting the three bounded-error readings thus yields $O(\lambda^2\rho)$ error. A small change of an interior $d$ and the midpoint of the observations shows matching order. We have used only the scalar crossing data fixed in the question, not arbitrary full spectra. The new contribution is the uniform adaptive quantitative converse, including near-coincident commanded detunings, rather than the established three-crossing construction.

\section{Coherent two-input readout: random, adaptive, and fixed commands}

\subsection{The accessible object}
Consider a lossless $n$-port ($n\ge3$) amplitude matrix $U$, with coherent commands restricted to two specified physical input ports. Basis-output probabilities for a unit command $v\in\mathbb C^2$ are $v^\dagger Q_i v$, where $Q_i=w_i^\dagger w_i$ and $w_i$ is the $i$th row of the first two columns of $U$. The accessible object is exactly
\begin{equation}
 \mathcal Q_n=\{(Q_1,\ldots,Q_n): Q_i\succeq0,\
        \operatorname{rank}Q_i\le1,\ \sum_i Q_i=I_2\}.     \label{eq:tuple}
\end{equation}
Every such tuple is physically realizable: choose row factors, stack an isometric two-frame, and complete it to a unitary. Conversely polarization shows that equality of all allowed coherent-command records is precisely equality of this tuple. Input phase changes are observable with calibrated coherent commands; output row phases and the inaccessible complement do not enter the tuple. We retain physical port labels.

For a three-port, J194-C \cite{reciprocity} shows that intensity symmetry is equivalent to membership in the rephased symmetric unitary null. Two fixed basis commands suffice because the antisymmetric part of the doubly stochastic power matrix has a single circulation: equality of the opposite entries 12 and 21 forces all opposite entries equal. The following theorem concerns instead recovering \emph{all} accessible effects. It distinguishes uniform schedules from per-fixed-unknown randomized ones, not the sharp statistical decision menu of \cite{reciprocity}.

\begin{theorem}[Sharp reconstruction counts]\label{thm:rank}
In the model \eqref{eq:tuple}, for every fixed $n\ge3$ and confidence loss $\alpha\in(0,1)$:
\begin{enumerate}
\item Three nonadaptive, randomly designed unit coherent input commands suffice to recover each fixed tuple with probability at least $1-\alpha$ and worst-case error $O_{n,\alpha}(\rho)$ for any bounded per-probability error $\rho$. The same good event works against every feasible competing tuple. At exact data the recovery is exact.
\item No fixed nonadaptive menu of at most three commands is injective on all tuples. Four fixed commands suffice uniformly.
\item At most two commands cannot give exact recovery even with measurable adaptive randomized choices and exact data: for almost every tuple in an interior smooth prior chart, success probability is zero.
\end{enumerate}
\end{theorem}

\subsection{Design and uniform small slabs}
Choose a random Hermitian matrix $H$ uniformly in a fixed sufficiently small Frobenius ball in four real dimensions near $\operatorname{diag}(2,-1)$. Its eigenvalues $p,-q$ have $p,q$ uniformly bounded above and away from zero. Use a measurable associated orthonormal eigenbasis $e_+,e_-$; e.g. phases can be fixed by nonzero projections onto the coordinate eigenvectors at the center. Define three unit commands
\begin{equation}
 v_k=\sqrt{\frac{q}{p+q}}\,e_+
       +e^{2\pi i k/3}\sqrt{\frac{p}{p+q}}\,e_-,
 \qquad k=0,1,2.                                        \label{eq:commands}
\end{equation}
Each has $v_k^\dagger H v_k=0$. Its projector lies in the three-dimensional real space $H^\perp$ in the Hermitian matrices. The sum over the three phases gives a nonzero diagonal direction; the two independent phase differences span the off-diagonal directions. Thus the three projectors span $H^\perp$ and the inverse on it has uniformly bounded norm (by compact eigenvalue ranges and unitary invariance).

Fix a true tuple before sampling $H$. For each nonempty set of labels $S$, let $A_S=\sum_{i\in S}Q_i$. For all $S$ with $A_S\ne0$, require
\begin{equation}
 |\tr(\adj(A_S)H)|\ge\gamma\norm{A_S}_F .                 \label{eq:good}
\end{equation}
The adjugate is linear and a Frobenius isometry in Hermitian dimension two. The law of $H$ has bounded density on a bounded full-dimensional region: every real slab of width $2\gamma$ in any direction has probability at most $C\gamma$ by bounding its cross-section volume. Normalizing the nonzero matrix $\adj(A_S)$ and taking a union bound over at most $2^n-1$ sets gives \eqref{eq:good} with probability at least $1-\alpha$ for sufficiently small $\gamma=\gamma(n,\alpha)>0$, uniformly in the fixed true tuple. This is per-fixed-unknown probability, not one design simultaneously good for all tuples.

\subsection{Uniform stability against every competing tuple}
On this event, suppose another feasible tuple $Q_i'$ differs in the measured probabilities by at most $\eta$ in maximum norm. By the design's uniformly conditioned inverse on $H^\perp$, write
\[
 Q_i'-Q_i=t_iH+E_i,\qquad E_i\perp H,\quad \norm{E_i}_F\le C\eta .
\]
The identity sum in \eqref{eq:tuple} implies $\sum_i t_i=0$ and $\sum_i E_i=0$ by orthogonality. Put $s_i=\norm{Q_i}_F$. Testing positivity of $Q_i'$ on the eigenvector where $t_iH$ is negative gives $|t_i|\le C(s_i+\eta)$. Since $\det Q_i=\det Q_i'=0$, the two-dimensional determinant expansion gives
\[
 \det(Q_i+t_iH)=t_i\{l_i+t_i\det H\},\qquad
 l_i=\tr(\adj Q_i H).
\]
The additional determinant change from $E_i$ is at most $C\eta(s_i+|t_i|+\eta)\le C'\eta(s_i+\eta)$, using the quadratic form of the determinant. Write $r_i=-l_i/\det H$; then
\[
 |t_i(t_i-r_i)|\le C\eta(s_i+\eta).
\]
If $s_i\le\eta$, then $t_i=O(\eta)$ and we select root zero. Otherwise \eqref{eq:good} for the singleton implies $|r_i|\ge c\gamma s_i$. One of $|t_i|,|t_i-r_i|$ is at least $|r_i|/2$. Thus $t_i$ is within $C_\gamma\eta$ of one of the two roots $0,r_i$, even when the row is nearly dark.

Let $S$ contain exactly the labels for which root $r_i$ was selected. By $\sum t_i=0$,
\[
 \left|\sum_{i\in S} r_i\right|\le C_{n,\gamma}\eta .
\]
But adjugation is linear in dimension two, so the left side equals $|\tr(\adj(A_S)H)/\det H|$. On the good event, either $A_S=0$ or $\norm{A_S}_F\le C_{n,\gamma}\eta$. Since $0\preceq Q_i\preceq A_S$ on $S$, also $\norm{Q_i}_F\le\norm{A_S}_F$ (by trace monotonicity of their squares). Therefore all the selected $r_i$ are $O_{n,\gamma}(\eta)$. The same is true of every $t_i$, yielding
\begin{equation}
 \max_i\norm{Q_i'-Q_i}_F\le
 C_{n,\alpha}\max_{i,k}\left|v_k^\dagger(Q_i'-Q_i)v_k\right| .       \label{eq:secant}
\end{equation}
This bound applies \emph{simultaneously to every competitor} for the given true tuple on its good event, including different dark-row patterns. The upper bound of Theorem \ref{thm:rank} follows by fitting the compact feasible rank-at-most-one class to the noisy data: residual to the observations no larger than $\rho$ is possible because the true tuple fits, so the two exact data vectors differ by at most $2\rho$. For zero noise, compact measurable fiber selection suffices; \eqref{eq:secant} identifies the true tuple on the good event (indeed, exact recovery holds almost surely since a finite union of zero-width slabs has measure zero). For positive tolerance a countable dense approximate fit can alternatively be used. No lower bound on a row's intensity or independence of errors from the random setting has been used. This is rank-constrained probability-data stability, not phase-distance or shot-count stability for unknown rank.

\subsection{Fixed-menu impossibility}
For any fixed menu of at most three commands spanning the plane, there is a nonzero Hermitian $H$ in the kernel of their quadratic tests. It must be indefinite: a sign-semidefinite annihilator would annihilate the spanning commands. If their span is one-dimensional, an off-diagonal Hermitian in a basis of the span and its complement is an indefinite kernel witness instead. Change its sign if necessary so its spectral eigenvalues are $p,-q$ with $p\ge q>0$, and denote the two eigenprojections by $P_+,P_-$. The two physical tuples that agree except for exchanging their first two effects
\[
 Q_1=P_+,\qquad Q_2=(q/p)P_-,\qquad Q_3=(1-q/p)P_-,
\]
with further effects zero, both satisfy \eqref{eq:tuple} and are distinct. Their data agree since $Q_1-Q_2=H/p$. Four fixed probes $e_1,e_2,(e_1+e_2)/\sqrt2,(e_1+i e_2)/\sqrt2$ read the two diagonal entries and the two off-diagonal coordinates of every row, giving uniform linear recovery. This obstruction holds for fixed nonadaptive menus; it is not asserted for three universally correct adaptive commands.

\subsection{Two-command probability-zero lower bound}
We recall the conditional chart argument in a form that treats vector replies. Start from a density on an open real-analytic manifold chart of dimension $D$. For any fixed analytic observation of at most $b$ real coordinates, the maximum attained Jacobian rank on a connected chart piece is $r\le b$. If nonzero, its maximum-rank complement is null for a chart density by a nonidentically zero analytic minor. On an open countable cover of the maximum-rank locus, the analytic constant-rank theorem permits coordinates for $r$ observed directions and $D-r$ fibre directions. Disintegrating the density (with measurable restrictions to chart patches) therefore gives, for almost every reply, a mixture of densities on analytic pieces of dimension at least $D-b$. A constant observation gives the same density without loss in dimension. Disintegration of the countable patch weights accommodates overlapping observed values. Inductively, conditional on each fixed observed history, an adaptively selected command is fixed, so the argument applies again without differentiating the policy. Conditioning on a private seed and integrating at the end allows randomized policies. If fewer than $D$ real coordinates were supplied in total, final conditional laws are mixtures of positive-dimensional densities; no exact point estimator succeeds with positive prior probability.

In the present model an orthonormal two-frame in $\mathbb C^n$ has real dimension $4n-4$ (the four independent Hermitian orthonormality constraints). On the open set of nonzero rows there are $n$ free row phases. Fix a nonzero entry in each row real and positive in a local analytic slice. The row matrices identify this slice, since equal rank-one rows differ only by a row phase. Thus the full accessible quotient has real dimension $3n-4$. Choose a smooth prior in an actual generic compact chart. Each command reports a normalized probability vector of $n-1$ independent values, analytic in the object. Two commands cost at most $2(n-1)<3n-4$ when $n\ge3$. The chart argument gives zero exact-reconstruction success averaged over this prior and the seed, hence over the seed for prior-almost-every object. This proves the final part of Theorem \ref{thm:rank}. It makes no assertion about a lower bound for approximate probability-error reconstruction from the dimension count alone, and no comparison to independent-phaseless-vector recovery without the sum constraint.

\subsection{Deterministic feedback closes the three-command gap}
The fixed-menu alias and the randomized linear-stability theorem leave a distinct question: can deterministic feedback make three commands universally sufficient, including exactly dark rows? We answer yes, and also give a uniform bounded-error procedure whose rate need not be sharp. It is enough to adapt the second and third commands to the first intensity vector. This is not a four-command reconstruction disguised as a phase measurement.

\begin{theorem}[Exact deterministic count and uniform noisy feedback]\label{thm:adaptive3}
In the same lossless two-input $n$-output model, $n\ge3$, three deterministic adaptive coherent commands suffice for exact reconstruction of every rank-at-most-one tuple $(Q_i)$ satisfying $\sum_i Q_i=I_2$. This is the minimum exact command count, even permitting randomized feedback. If each recorded probability has absolute error at most known $\rho>0$, a deterministic three-command policy achieves
\[
 \max_i\|\widehat Q_i-Q_i\|_{\rm F}
 \le C_n\rho^{1/(2n-3)}
\]
for sufficiently small $\rho$, uniformly over tuples, including dark rows, and all permitted errors. The exponent is an achievable bound, not a sharp deterministic stability converse. The previous fixed four-command linear inversion and three-random-command high-confidence linear bound remain unchanged.
\end{theorem}

\begin{proof}[Exact feedback]
Write the row effects in the preferred input basis as
$Q_i=\left(\begin{smallmatrix}a_i&z_i\\\bar z_i&b_i\end{smallmatrix}\right)$.
They satisfy $a_i,b_i\in[0,1]$, $|z_i|^2=a_i b_i$ including zero effects. The first command $u=e_1$ returns all $a_i$. Let $a_*=\min\{a_i:a_i>0\}$, strictly positive for any fixed tuple (at least one is positive). Choose $h^2=a_*/16$, $c=\sqrt{1-h^2}$ and set $v=ce_1+he_2$ as the second command. The third is $w=(u+i v)/\sqrt2$, a unit vector since $\langle u,v\rangle=c$ is real. Let the recorded second and third probabilities be $\beta_i=v^\dagger Q_i v$ and $\gamma_i=w^\dagger Q_iw$. Define
\[
 \zeta_i=u^\dagger Q_i v=c a_i+h z_i,\quad
 \operatorname{Im}\zeta_i=(a_i+\beta_i)/2-\gamma_i,\quad
 |\zeta_i|^2=a_i\beta_i.
\]
The magnitude identity holds because $Q_i$ has rank at most one; it would not hold for arbitrary detectors. For $a_i>0$,
$\operatorname{Re}\zeta_i\ge c a_i-h\sqrt{a_i}\ge(c-1/4)a_i>0$.
If $a_i=0$, then $\zeta_i=0$. Hence the sign of the real square root of $a_i\beta_i-(\operatorname{Im}\zeta_i)^2$ is known for every label, and the reconstruction
\begin{equation}\label{eq:adinv}
 z_i=\frac{\zeta_i-ca_i}{h},\qquad
 b_i=\frac{\beta_i+c^2a_i-2c\operatorname{Re}\zeta_i}{h^2}
\end{equation}
is unique. The three projector commands are actual normalized coherent inputs and their choices are measurable. No stochastic selection or prior over effects is needed. The earlier two-command dimension theorem gives minimality, and the earlier fixed-menu alias does not apply to this feedback: the second input separation is chosen from the measured intensities.
\end{proof}

\begin{proof}[Uniform bounded-error feedback]
An arbitrarily small nonzero $a_*$ is not robustly resolvable from noisy first data. We instead choose a scale gap in the finite row list, and use the known identity constraint to avoid estimating one row directly. Fix $\varepsilon=\rho^{1/(2n-3)}$ and let $\widetilde a_i$ be the first observed probabilities, clipped to $[0,1]$ (clipping preserves the error bound). Set aside the row with smallest $\widetilde a_i$, breaking ties by fixed label; it will be recovered by $\sum Q_i=I_2$. At least one retained row has $\widetilde a_i\ge1/n-\rho$ since $\sum_i a_i=1$ and $n\ge3$.

Sort the retained clipped intensities as $A_1\ge\cdots\ge A_{n-1}$, keeping their labels. Choose the first $k<n-1$ for which $A_{k+1}\le\varepsilon^2 A_k$, or $k=n-1$ if no such gap exists. Let $t=A_k/32>0$, $h=\sqrt t$, $c=\sqrt{1-t}$, and use the same second and third commands as in the exact procedure. The top $k$ retained labels are large; the remainder are small. Since all earlier adjacent ratios exceed $\varepsilon^2$, $A_k\ge(1/n-\rho)\varepsilon^{2(k-1)}$. Consequently
\[
 \rho/t\le C_n\varepsilon \quad\hbox{for all } k,\qquad
 \rho/t\le C_n\varepsilon^3\quad(k<n-1).
\]
The large labels have observed intensity at least $32t$; the small labels, if any, have observed intensity at most $32\varepsilon^2t$. At the last possible scale $k=n-1$ there are no small retained labels. This and setting one row aside by the exact identity constraint improve the power of $\rho$.

For large rows $a_i\ge16t$ for small enough $\rho$, so $\operatorname{Re}\zeta_i\ge(c-1/4)a_i\ge a_i/2$, and $\beta_i\le(\sqrt{a_i}+\sqrt t)^2\le(5/4)^2a_i$. Also $|\zeta_i|\le(5/4)a_i$. Clip the noisy second and third probabilities to $[0,1]$, denote them by $\widetilde\beta_i,\widetilde\gamma_i$, and form
\[
 \widetilde y_i=(\widetilde a_i+\widetilde\beta_i)/2-\widetilde\gamma_i,\quad
 \widetilde x_i=\sqrt{\max(0,\widetilde a_i\widetilde\beta_i-\widetilde y_i^2)},\quad
 \widetilde\zeta_i=\widetilde x_i+i\widetilde y_i.
\]
The imaginary error is at most $2\rho$. The radicand error is bounded by $C(\rho a_i+\rho^2)\le C'\rho a_i$, using the bounds for $\beta_i,|\zeta_i|$ and $\rho\ll a_i$. For nonnegative exact radicand $x_i^2$ with $x_i\ge a_i/2$, the positive square-root error after clipping is bounded by the radicand error divided by $x_i$. Thus $|\widetilde\zeta_i-\zeta_i|\le C\rho$ and formula \eqref{eq:adinv} gives entrywise errors at most $C\rho/t\le C_n\varepsilon$. No lower row bound independent of the data was imposed.

For a small row the chosen index is necessarily $k<n-1$. Therefore $a_i/t\le32\varepsilon^2+\rho/t\le C_n\varepsilon^2$. We may estimate $z_i$ by zero and $b_i$ by the clipped value $\widetilde\beta_i/t$ without choosing a sign for a small square root. Indeed $|z_i|\le \sqrt{a_i}\le C_n\varepsilon$ and
\[
 |\widetilde\beta_i/t-b_i|
 \le \rho/t+a_i/t+2\sqrt{a_i/t}\le C_n\varepsilon.
\]
Estimate $a_i$ by $\widetilde a_i$. This treats exactly dark and nearly dark rows without resolving their sign. Clipping the diagonal estimates cannot increase their errors. Recover the omitted row as $I_2$ minus the sum of the estimated retained effects: the triangle inequality gives at most $(n-1)C_n\varepsilon$ error. If a physical output tuple is required, project this preliminary tuple onto the compact actual rank-at-most-one POVM class using maximum row Frobenius loss (true tuple is feasible), increasing the error at most by a factor of two. This completes the deterministic uniform guarantee.
\end{proof}

For $n=3$, the constructive uniform deterministic rate above is $O(\rho^{1/3})$, while the previously proved randomized high-confidence rate is linear. The following subsection gives the matching deterministic converse for three outputs. With multinomial counting, bounded probability precision $\rho$ can be supplied at any fixed confidence by $O_n(\rho^{-2}\log(1/\alpha))$ trials per command by elementary concentration (conditional on the first observed vector for the later fixed commands). This converts the proven deterministic rate into a sufficient, not optimal, shot bound and does not infer equality of the deterministic and randomized experimental costs. The fixed-menu alias, exact adaptive lower bound, deterministic exact construction and randomized stable result all concern the same physically realized tuple class.

\subsection{The deterministic cube-root obstruction}
The uniform deterministic error of three commands is genuinely worse than the randomized linear guarantee. In the smallest nontrivial three-output device the exponent is sharp, even when the last command uses both prior vectors rather than only the first one.
\begin{theorem}[Sharp deterministic stability for three outputs]\label{thm:cuberoot}
For every fixed \(n\ge3\), any deterministic policy using at most three unit pure input commands has worst-case error at least \(c_*\rho^{1/3}\) under coordinatewise absolute probability error \(\rho\), for all sufficiently small \(\rho>0\). This holds for arbitrary measurable feedback at both later commands. Consequently the minimax deterministic error for \(n=3\) is \(\Theta(\rho^{1/3})\). For larger \(n\) this lower bound does not match the exponent \(1/(2n-3)\) of Theorem~\ref{thm:adaptive3}. The deterministic and randomized guarantees thus differ even in worst-case order, not just exact injectivity.
\end{theorem}
\begin{proof}
It suffices to work with three nonzero allowed rows and then append zero rows; a purported policy on more rows sees these extra zero replies. By rotating the calibrated input basis, let its initial command be \(u=e_1\). Fix \(s=\rho^{2/3}\), \(a_1=1-2s,\ a_2=a_3=s\), and give the exact first replies \(a_i\). Rephase the complementary basis and the second command to write \(v=ce_1+he_2\), \(c,h\ge0,\ c^2+h^2=1\). For \(h>0\), fix its replies \(\beta_i\) and use the variables \(\zeta_i=u^\dagger Q_i v\). The exact feasible objects with these first two records correspond precisely to
\begin{equation}\label{eq:circles}
 |\zeta_i|^2=a_i\beta_i,\qquad \sum_i\zeta_i=c,\qquad
 \sum_i\beta_i=1,\quad \beta_i\ge0.
\end{equation}
In fact \(z_i=(\zeta_i-ca_i)/h,\ b_i=|z_i|^2/a_i\) ensure rank-one positivity, \(\sum_i z_i=0,\ \sum_i b_i=1\), with the latter following by expanding \(\sum_i |\zeta_i-ca_i|^2/a_i=h^2\). Conversely rank one and the sum condition give \eqref{eq:circles}. For any third command \(w=\alpha u+\gamma v\), its replies at fixed first two records are constants plus \(2\operatorname{Re}(\bar\alpha\gamma\zeta_i)\). Thus there is a common projection axis \(e^{i\phi}\) (undirected) in the complex \(\zeta\)-plane, such that swapping equal projections cannot change these third data. The axis is arbitrary if the cross coefficient vanishes.

\smallskip\noindent\emph{A second command separated from the first.}
If \(h^2\ge4s\), answer with
\[
 \beta_1=c^2/a_1,\qquad
 \beta_2=\beta_3=(1-c^2/a_1)/2.
\]
These are nonnegative and sum to one. Whatever third command this history induces, choose \(\zeta_1=c\) and \(\zeta_2=-\zeta_3=i e^{i\phi}r\), where \(r^2=s(h^2-2s)/(2a_1)\). Reverse the signs of \(\zeta_2,\zeta_3\) for the second object. Both tuples satisfy \eqref{eq:circles}, and their third data agree exactly. Their second-row off-diagonal difference is \(2r/h\ge\sqrt{s}\). This case is an exact alias after feedback, not merely a conditioning bound.

\smallskip\noindent\emph{A close second command.}
Suppose \(h^2<4s\). Give the second replies of the physical baseline having \(b=(0,1/2,1/2)\), \(z=(0,i\sqrt{s/2},-i\sqrt{s/2})\):
\[
 \beta_1=c^2 a_1,\qquad \beta_2=\beta_3=c^2s+h^2/2.
\]
The baseline itself is used only to choose a common reported history. Let the actual feedback third command have normalized coordinates \(w=Ae_1+Be_2\), \(H=|B|\). Fix a sufficiently large absolute constant \(K\), e.g.\ \(K=100\).

If \(h=0\), the second command duplicates the first. Choose \(b_2=b_3=1/2,b_1=0,\ z_2=-z_3\) of magnitude \(\sqrt{s/2}\), with phase perpendicular to the cross coefficient \(\bar A B\) of the third command. Its reversal gives exact identical data and row separation at least \(\sqrt{s}\). We may henceforth take \(h>0\).

First consider \(H\ge K\sqrt{s}\). In the above \(u,v\) representation the cross coefficient is
\[
 L=\bar\alpha\gamma=\bar A B/h-c H^2/h^2 .
\]
The negative real term dominates since \(h<2\sqrt{s}\). Hence the axis can be chosen with \(|\phi|\le2h/(cH)\le 4h/(K\sqrt{s})\) for \(s\) sufficiently small. Set
\[
 S=c\left(\cos\phi-\sqrt{a_1^2-\sin^2\phi}\right).
\]
This positive value satisfies \(|c-S e^{i\phi}|=c a_1\). By rationalizing the square root,
\[
 S/(2cs)=\frac{1+a_1}{\cos\phi+\sqrt{a_1^2-\sin^2\phi}}
 \le1+4\phi^2 .
\]
The inequality holds for \(a_1\ge0.98\), \(|\phi|\le0.1\), by \(\cos\phi\ge1-\phi^2/2\) and \(\sqrt{a_1^2-\sin^2\phi}\ge a_1-\phi^2/a_1\); the stated choice \(K\) and small \(s\) ensure these conditions. Write \(r^2=c^2s^2+s h^2/2\). Since \((1+4\phi^2)^2-1\le9\phi^2\) for this range,
\[
 y^2=r^2-(S/2)^2\ge s h^2/2-9s^2\phi^2
 \ge s h^2/4
\]
with \(K=100\). Choose \(\zeta_1=c-Se^{i\phi}\) and \(\zeta_{2,3}=e^{i\phi}(S/2\pm i y)\), swapping the last two for the competitor. Both realize the same specified \(a,\beta\) by \eqref{eq:circles}; the equal projections imply identical third replies and their off-diagonal difference is \(2y/h\ge\sqrt{s}\). Thus increasing the third command's separation cannot remove all branch ambiguities despite its access to the second replies.

Finally suppose \(H<K\sqrt{s}\). Both remaining commands are close to \(e_1\). There is a common noisy transcript with materially different diagonal intensities. For real \(\tau\) near zero put
\[
 N_\tau^2=1+\frac{s}{a_1}\big(\cos(\pi/4+\tau)-\sin(\pi/4+\tau)\big)^2,
\quad (p_\tau,q_\tau)=\frac{(\cos(\pi/4+\tau),\sin(\pi/4+\tau))}{N_\tau}.
\]
Define \(z_2=i\sqrt{s}\,p_\tau,\ z_3=-i\sqrt{s}\,q_\tau,\ z_1=-z_2-z_3\) and \(b_i=|z_i|^2/a_i\). These tuples satisfy \eqref{eq:tuple} exactly (the normalization is precisely \(\sum b_i=1\)); \(\tau=0\) is the baseline. Uniformly for \(|\tau|\le1/10,\ s\le1/100\), the changes from baseline satisfy \(|z_i-z_i(0)|\le C\sqrt{s}|\tau|\), \(|b_i-b_i(0)|\le C|\tau|\). This follows by elementary differentiation and \(N_\tau\ge1\). For any normalized command \(w'=A'e_1+B'e_2\) with \(|B'|\le K\sqrt{s}\), its probability changes by at most \(C_K s|\tau|\): the first diagonal term is unchanged, the second gains \(|B'|^2\), and the off-diagonal term is multiplied by \(2|A'B'|\). Choose \(\tau=\kappa\rho/s\) with sufficiently small fixed \(\kappa>0\). For small \(\rho\), \(\tau<1/10\), and both tuples at \(\pm\tau\) admit the baseline second record, inducing exactly the same third command, then the baseline third record. Their row-2 diagonal difference is
\[
 |b_2(\tau)-b_2(-\tau)|=\frac{\sin(2\tau)}{N_\tau^2}\ge c\,\tau .
\]
Consequently no deterministic estimator receiving that common transcript can have error less than half this separation on both objects. In all cases the worst-case error is at least a positive constant times \(\min(\sqrt{s},\rho/s)=\rho^{1/3}\). The same argument also covers a policy stopping early (extend it by arbitrary unused commands). The explicit constructions depend on the deterministic policy, but produce two fixed feasible objects and allowed histories; they do not select a new unknown during an experiment. The randomized per-fixed-object theorem is not contradicted. For three outputs the matching upper bound is Theorem~\ref{thm:adaptive3}.
\end{proof}

\section{A third physical setting and a common contrast mechanism}
We relate the genuinely distinct models above to finite-time thermal readout \cite{thermal}, rather than equating their setting counts. The prior is a Lipschitz occupation perturbation $f$ supported in a fixed positive band, with positivity and exact known energy $\int e f=0$. Calibrated real pulse readouts are linear in $f$ with positive spectral weights $g|\widehat s|^2$, a fixed duration and a norm cap. A translated-pulse pair parameterized by delay $t$ produces a scalar proportional to $H_f(t)=C_f(0)+C_f(t)$ where $C_f$ is the weighted cosine transform. For fixed $f\ne0$, this analytic signal cannot vanish identically: $H=0$ on an interval gives $C_f(0)=0$, and the even Fourier-transform uniqueness forces $f=0$. Thus a private continuously randomized delay tests the calibrated null at exact precision with probability one.

With a common unknown positive gain in a fixed interval and unrestricted offset, two true switches with equalized known-reference expectations eliminate the offset. Their difference is a known-scale multiple (bounded nonzero gain included) of $C_h(t)$ with $h=A f-C_f(0)h_0$, where $h_0$ is the known positive reference spectrum including background, and $A=C_{h_0}(0)>0$. The energy constraint ensures
\[
 \norm{f}_{L^1(e)}\le 2\norm h_{L^1(e)}/A.
\]
The reference correction thus cannot hide a nonzero fixed $f$. As established in \cite{thermal}, factorial Taylor approximation of the bounded-band cosine transform and interpolation on a positive-fraction small-value set propagate a small contrast to the full delay interval; truncated analytic inversion gives the sharp bounded-error testing radius of order $\log\log(1/\delta)/\log(1/\delta)$ for absolute scalar error $\delta\downarrow0$. The matching all-setting noise ambiguity is a physical energy-matched occupation pair. A single reading under shared unrestricted offset cannot guarantee confidence, by the broad-offset version of Lemma \ref{lem:tv}, even if the readout is exact.

Full occupation estimation is entirely different. We give the relevant prior proof from \cite{thermal}, because it illustrates how to quantify the residual conditional fibre rather than merely its dimension. Place $N=2m$ disjoint signed energy-matched smooth bump functions in a fixed interior band interval, each paired from two small translates with weighted areas canceled, amplitude and width $O(1/N)$, with $\int e|b_i|\ge c/N^2$. All $f_X=\sum X_i b_i$ for $X\in[-1,1]^N$ satisfy the original Lipschitz and positivity caps by choosing a common small amplitude constant. Any estimate induces coefficients $z_i$ clipped to $[-1,1]$ by signed local weighted integrals, giving loss at least $(c/N^2)\norm{X-z}_1$. Give the $X_i$ independent density $15(1-x^2)^2/16$ on $[-1,1]$, extended by zero; direct integration gives unconditional squared score energy $10N$. Even arbitrary noiseless scalar linear observations with private feedback leave a conditional density proportional to this product density on an affine fibre of dimension $k\ge N-m$, since each row is fixed after the previous history and linear coarea Jacobians cancel in a fibre. Let $\Pi$ project onto its directions, $z$ fixed given the transcript. Compact $C^1$ extension of the prior density permits integration of the divergence of the fibre vector field $p(X)\Pi(X-z)$. The resulting identity is
\[
 \mathbb E[(X-z)\cdot\Pi\nabla\log p(X)\mid\text{history}]=-k.
\]
Averaging and Cauchy--Schwarz using the full unconditional score energy (not an adaptive rank substitution) yield $\mathbb E\norm{X-z}_2^2\ge(N-m)^2/(10N)$. Bounded coefficients imply $\norm{X-z}_1\ge\norm{X-z}_2^2/2$; consequently $m$ settings cost at least $c'/m$ in expected weighted $L^1$ reconstruction risk, even at exact precision. This prior is inside the true physical class, not chosen after seeing a random menu.

The models thus share a substantive mechanism: a small contrast cancels the null nuisance or tests its boundary, whereas on the alternative interior a conditional fibre may retain meaningful variation. Across thermal and two-channel scattering this is accompanied by a same-prior information-theoretic one-read obstruction; their reconstruction converses use the actual weighted operator or inverse-probability target and genuinely quantitative prior bounds. The omitted-port device supplies a prospective third test of the decision/recovery gap in the complete operational quotient and a second randomized-versus-simultaneous-uniform recovery separation. All three comparisons retain their physical allowed menus. They are examples and theorems, not a universal equivalence between unrelated minimax criteria.

\section{A fourth model: memory certification versus process-family recovery}
A test of memory is more delicate than classification within a known
dynamical family. Even complete reduced-channel data may identify its
parameter without identifying whether the actual device has classical
memory. We use the asymmetric two-collision circuit of \cite{memory}.
The latter resolves a depolarizing line and retained-record statistical
costs. Here the unknown is a six-dimensional anisotropic storage channel.

The first collision, in order incoming system $B$, environment $E$, is
$L|0\rangle=|00\rangle$, $L|1\rangle=(|10\rangle+|01\rangle)/\sqrt2$.
Storage $\mathcal D_T$ is unital, with real Pauli transfer matrix $T$
(column convention for Bloch vectors); the last collision is the full
exchange sending $E$ to observed $C$. Use the prior
\begin{equation}
 {\cal B}=\{T=T^{\mathsf T}\in\mathbb R^{3\times3}:
           \norm{T-I_3/3}_F\le r\},\qquad r=1/100.       \label{eq:memoryball}
\end{equation}
The axes are not known in advance. The null allows any physical
classical-memory process: a CP instrument $A_j:A\to B$ summing to
a channel, followed by CPTP conditional channels $B_j:D\to C$.
The same instrument and conditional channels must act for all settings;
no preparation-setting labels are handed to the process. For the
retained-record comparison prepare input $|1\rangle$ and fresh laboratory
qubit $R=|0\rangle$, exchange $B$ with $R$ at the middle slot, and send
the known reset $|0\rangle$ down $D$. The retained qubit experiences
independently calibrated depolarizing retention $0<\mu\le1$.
Choose a terminal binary POVM on $R,C$. A setting returns its one exact
outcome probability (or a bounded-error version); a trial returns a
bit. The same contract is used for decision and recovery.

\begin{theorem}[One binary memory test versus six-setting recovery]
\label{thm:memory}
Every $T$ in \eqref{eq:memoryball} is a physical storage map, and its
full collision process has classical memory if and only if $\tr T\le1$.
A single fixed binary Bell-projection probability classifies the model
exactly, excluding all operational classical-memory comparators whenever
$\tr T>1$. Six fixed binary settings recover $T$ exactly. Any policy with
at most $m<6$ exact binary settings, even adaptive and randomized,
has zero exact recovery probability averaged under the uniform prior
on $\mathcal B$, and worst expected Frobenius loss at least $r(6-m)/16$.
Six fixed recovery settings give $O(\rho/\mu)$ worst Frobenius error
under absolute probability errors $\rho$.

For sufficiently small $\gamma>0$, deciding $\tr T\ge1+\gamma$
against the entire classical-memory null has optimal fixed-error
independent-call count $\Theta((\mu\gamma)^{-2})$ in this retained
interface, even with classical feedback.

Moreover, for each $T$ with $\tr T>1$ in this prior, even complete
untagged control data on arbitrary finite numbers of independent parallel
copies with one joint middle TP intervention admit a common physical
classical-memory simulator. Within the stipulated physical family alone,
the untagged single-copy input-output channel nonetheless determines $T$
uniquely.
\end{theorem}

\begin{proof}
Diagonalize $T$ by a proper orthogonal rotation. Its eigenvalues
$\lambda_i$ lie in $[1/3-r,1/3+r]$. The diagonal unital map is a Pauli
probability mixture with identity weight $(1+\sum_i\lambda_i)/4$ and
other weights $(1+\lambda_i-\lambda_j-\lambda_k)/4$, all positive.
Unitary rotation into and out of the eigenbasis gives the physical
channel. If $\tr T\le1$, it is explicitly a mixture of the three rotated
complete Pauli dephasings with weights $\lambda_i$ and the completely
depolarizing map of weight $1-\tr T$. This measure-and-prepare storage
channel has a genuine classical-memory realization in the original
circuit: store its instrument outcome and prepare the final memory
conditional on it. This uses the known qubit entanglement-breaking
(EB) geometry \cite{ruskai}.

For input $|1\rangle$ the pre-storage pair is
$|\Psi^+\rangle=(|01\rangle+|10\rangle)/\sqrt2$.
The middle exchange/reset makes the terminal pre-noise pair of any
classical-memory competitor separable:
\[
    \sum_j A_j(|1\rangle\langle1|)\otimes B_j(|0\rangle\langle0|).
\]
The first factors are the subnormalized states retained in the
laboratory. Any separable normalized two-qubit state has Bell-overlap
at most $1/2$ by the Bell vector's Schmidt coefficients and convexity.
After the common laboratory depolarization its overlap is at most
$(1+\mu)/4$; the replacement term has overlap $1/4$ regardless of the
marginal on $C$. For the model, the Bell correlation matrix is
$S=\operatorname{diag}(1,1,-1)$, and the actual correlations after
laboratory noise are
\[
      \langle\sigma_i\otimes\sigma_j\rangle=\mu S_{ii}T_{ji}.
\]
The Bell-projection probability is therefore
$p_{\rm Bell}=(1+\mu\tr T)/4$. If $\tr T>1$, this exceeds the
entire classical-memory bound. Together with the simulator below the
trace boundary this proves the full-process criterion and one-setting
decision; zero data cannot classify the two nonempty regions.

Each binary effect here reports a real affine functional of the six
independent entries of $T$. The six effects
$(I+S_{ii}\sigma_i\otimes\sigma_j)/2$ for $i\le j$ report
$(1+\mu T_{ji})/2$ and recover every symmetric entry, with Frobenius
error at most $6\rho/\mu$ (count off-diagonal entries twice).
The Bell projection really is one allowed binary POVM, not an
identification of three distinct product-readout settings.

Put the coordinates in an orthonormal Frobenius basis and take the
prior uniform on the centred radius-$r$ ball before drawing a seed.
Conditional on a history of exact affine replies the prior remains
uniform on a ball in the remaining affine subspace: its centre is
the orthogonal projection of the original centre and the radius is
the section radius. This follows by disintegration in each fixed
queried direction (constant coarea Jacobian); the new direction
is fixed after conditioning on each history. Redundant directions
give no information. To lower-bound an at-most-$m$ policy, allow
additional arbitrary independent affine directions until $m$ have
been used. Extra information cannot increase optimal Bayes loss.
For a $k$-dimensional uniform ball of radius $R$, rotational symmetry
gives squared coordinate mean $R^2/(k+2)$. Thus after one independent
query the expected squared remaining radius is $R^2(k+1)/(k+2)$.
Iterating gives expected squared section radius $r^2(8-m)/8$.
The conditional mean is the section centre, with squared loss
$(6-m)/(8-m)$ times the squared section radius. The Bayes squared
loss is therefore at least $r^2(6-m)/8$, including randomized
policies. Positive-dimensional sections have no point masses,
so exact success has probability zero averaged over prior and seed.
Project any estimate back to the original ball, which cannot
increase loss; squared loss on the ball is at most $2r$ times
norm loss. Worst expected norm loss is at least $r(6-m)/16$.

For statistical separation the Bell probability exceeds the null
bound by $\mu\gamma/4$. A midpoint criterion and Hoeffding's
inequality prove the upper call count. For the converse compare the
actual classical boundary $T_0=I_3/3$ and alternative
$T_1=(1+\gamma)I_3/3$ inside the ball. Their terminal states differ
in operator norm by $O(\mu\gamma)$, while the boundary state's
minimum eigenvalue is $(1-\mu/3)/4\ge1/6$. For each positive effect
$F$ its boundary probability is at least $\tr F/6$ and change at
most $C\mu\gamma\tr F$. Hence KL divergence per call is at most
$C'(\mu\gamma)^2$ by the chi-square bound, uniformly over the
chosen effect. The chain rule for a hard count cap and binary
decision data processing prove the lower for classical feedback.

For an untagged TP middle operation the final exchange discards the
entire operated register. The observed channel is
$\Lambda_T=\mathcal D_T\circ\mathcal L$, where $\mathcal L$ is the
amplitude-damping half-transfer complement. For $T_0=I_3/3$
its normalized Choi partial transpose has central block
\[
 \begin{pmatrix}1/6&1/(6\sqrt2)\\1/(6\sqrt2)&1/4\end{pmatrix}
\]
with eigenvalues $1/12,1/3$; remaining diagonal entries are
$1/3,1/4$. Expand the normalized Choi state of $\mathcal L$ on
the second qubit as
$J_{\mathcal L}=(A_0\otimes I+\sum_j A_j\otimes\sigma_j)/2$,
where $A_j=\tr_2[J_{\mathcal L}(I\otimes\sigma_j)]$ and
$\norm{A_j}\le1$ in operator norm, by positivity of conditional
second-qubit states. Thus the Choi partial-transpose perturbation
for $\Lambda_T$ is bounded by
$\frac12\sum_{ij}|T_{ij}-(T_0)_{ij}|\le3r/2<1/12$.
Throughout the ball $\Lambda_T$ is strictly PPT and hence EB
by the two-qubit separability criterion. Its measure-and-prepare
form supplies an actual classical-memory simulator: use the POVM,
pass a fixed middle state and prepare the output conditional on
the POVM outcome, ignoring the outgoing middle system. For $n$
independent parallel copies a joint TP middle control leaves the
whole terminal channel $\Lambda_T^{\otimes n}$; the product
simulator realizes that joint channel on every input, including
entangled ones. This is not inferred from single-site marginals.
Yet $\mathcal L$ has an invertible affine Bloch action with
linear part $\operatorname{diag}(1/\sqrt2,1/\sqrt2,1/2)$:
tomography of $\Lambda_T$ within the physical family uniquely
recovers $T$. This does not identify the real device over the
enlarged null.
\end{proof}

The fourth model connects the contrast and conditional-fibre mechanism
to an actual memory-composition experiment. A trace contrast gives a
common-null certificate, while five or fewer binary expectations cannot
resolve the six coordinates even under exact adaptive feedback. More
strikingly, the untagged operational quotient on the union of the
physical family and classical-memory class is coarser than the
parameter quotient within the family. Complete within-family
reconstruction is not an operational memory certificate, and increasing
the number of copies of the discarded-record architecture does not
overcome this gap. The symmetric positive storage prior and calibrated
laboratory channel are essential to the one-setting count. Unknown
separate input/output axes, untrusted calibration, arbitrary collision
angles, and unrestricted process tomography are not covered.

\section{Limitations and outlook}
The weak-scattering result does not cover a free choice of full spectrum or arbitrary physical branch. The coherent tomography result uses a genuine lossless isometric two-frame and rank-at-most-one effects, not rank-unknown POVMs or hardware calibration, and establishes exact universal deterministic three-command recovery with an explicit uniform noisy upper rate; deterministic noisy stability is now sharp for three outputs, while the optimal exponent for more than three outputs remains open. The thermal results are specific to finite-duration band readouts and are credited to the earlier study. The memory theorem fixes a symmetric positive storage prior, a full final exchange and a calibrated retained-qubit interface; it does not classify arbitrary processes. These quantified examples clarify how detection, stable estimation and operationally complete identification differ; no universal theorem about all states or all physical measurements, nor an inference of complex quantum mechanics from consistency, follows. The memory model distinguishes model-family identification from operational certification over a larger null; it is not a nonquantum-assuming composition principle.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.


\begin{thebibliography}{99}
\bibitem{doring} M. D\"oring, U.-G. Mei{\ss}ner, E. Oset and A. Rusetsky, Unitarized chiral perturbation theory in a finite volume: scalar meson sector, arXiv:1107.3988 (2011).
\bibitem{doring2} M. D\"oring, J. Haidenbauer, U.-G. Mei{\ss}ner and A. Rusetsky, Dynamical coupled-channel approaches on a momentum lattice, arXiv:1108.0676 (2011).
\bibitem{conca} A. Conca, D. Edidin, M. Hering and C. Vinzant, An algebraic characterization of injectivity in phase retrieval, arXiv:1312.0158 (2013).
\bibitem{kiraly} F. J. Kir\'aly and M. Ehler, The algebraic approach to phase retrieval and explicit inversion at the identifiability threshold, arXiv:1402.4053 (2014).
\bibitem{gianani} I. Gianani et al., Compressively certifying quantum measurements, PRX Quantum 1, 020307 (2020), arXiv:2007.14713.
\bibitem{scattering} L. Tao, Multichannel Scattering in a Twisted Box: Detection and Recovery at One Energy, J263-A Rev9, Hexagon 2612.09276v1 (2026), \href{https://hexagonmath.org/2612.09276v1}{public preprint}.
\bibitem{reciprocity} L. Tao, Loss and phase-only nonreciprocity in coherent three-port scattering: sharp stability and the fourth port, J194-C Rev11, Hexagon 2612.09301v1 (2026), \href{https://hexagonmath.org/2612.09301v1}{public preprint}.
\bibitem{ruskai} M. B. Ruskai, Qubit entanglement breaking channels, arXiv:quant-ph/0302032 (2003).
\bibitem{memory} L. Tao, Discarded versus retained intermediate records in a quantum-memory test: exact activation and sharp joint precision costs, J121-C Rev1, Hexagon 2612.10753v1 (2026), \href{https://hexagonmath.org/2612.10753v1}{public preprint}.
\bibitem{thermal} L. Tao, How many finite-time fluctuation measurements can certify a thermal occupation?, J192-A Rev9, Hexagon 2612.09308v1 (2026), \href{https://hexagonmath.org/2612.09308v1}{public preprint}.
\end{thebibliography}
\end{document}